\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={For local equivalence relations with a basis of connected open charts over sober spaces, coproducts characterize quotient \'etendues},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Inv}{\mathcal I}
\newcommand{\LK}{\operatorname{Lker}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Hom}{\operatorname{Hom}}
\title{For local equivalence relations with a basis of connected open charts over sober spaces, coproducts characterize quotient \'etendues}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}

\begin{document}
\maketitle

\begin{abstract}
Let a local equivalence relation admit a basis of open quotient maps to sober spaces with connected fibres. Its invariant sheaves form a Grothendieck topos if and only if they admit small coproducts. The topos is then a topological \'etendue. Countable coproducts suffice on first countable spaces. We classify the resulting quotient morphisms, with all compatible continuous maps, by a local criterion on their inverse images. Closure of invariant \'etale maps under composition corresponds to local-to-global descent over every open of an atlas. For a fixed sober atlas space, descent forces every locally constant sheaf on every fibre to be constant for all such maps exactly when each point is locally closed.
\end{abstract}

\section{Two conditions on invariant sheaves}

Hua \cite[Part II, Problem 9, p.~449]{Hua} asks under what hypotheses a local equivalence relation on a space $X$ is equivalent data to a quotient map from $\Sh(X)$ to a topological \'etendue. We use $\Sh(X)$ for his $\operatorname{Top}(X)$ and $r$ for his $R$. We take the quotient by invariant sheaves of sets as in SGA~4 \cite[IV, 9.8.2(e), 9.8.3(h)--(k)]{SGA}. The question has two parts. When does this category give a quotient topos at all? When can one require the fibres of the quotient map to be simply connected?

A \emph{local equivalence relation} $r$ on $X$ is given by equivalence relations on members of an open cover whose restrictions agree in a neighbourhood of each point in each overlap. We identify presentations agreeing in the same local sense. Pullback by a continuous map acts on representatives by inverse image of graphs. We use graph inclusion, the reverse of the refinement order of \cite[IV, 9.8.3(b)]{SGA}. A map $u:(X,r)\to (X',r')$ is continuous with $r\subseteq u^*r'$ locally.

A \emph{chart} in this paper is an open continuous surjection $q:U\to T$ from an open subspace of $X$ onto a sober space, with connected fibres, whose kernel relation represents $r|_U$. Connected spaces are nonempty. Throughout, we require that chart domains form a basis. This is a simultaneous condition on the fibres. For a sheaf $A$ on $X$, say that $A$ \emph{descends on} $q$ if $A|_U\simeq q^*B$ for some sheaf $B$ on $T$. Write $\Inv(X,r)$ for the full subcategory of $\Sh(X)$ of sheaves descending on a covering family of charts, allowed to depend on $A$. We verify the description by invariant sheaves below. With the relation having a single class on $X$, this is the category of locally constant sheaves.

\begin{theorem}\label{main}
For $(X,r)$ as above the following are equivalent.
\begin{enumerate}
\item\label{sum} The category $\Inv(X,r)$ admits all small coproducts.
\item\label{atlas} There is a covering family of charts on which every object of $\Inv(X,r)$ descends.
\item\label{etendue} The category $\Inv(X,r)$ is a topological \'etendue.
\item\label{topos} The category $\Inv(X,r)$ is a Grothendieck topos.
\end{enumerate}
In \ref{sum} it suffices to take coproducts of at most $\kappa$ objects if $\kappa$ is infinite and every point has a neighbourhood basis of size at most $\kappa$. Under these conditions the inclusion is the inverse image of a connected, locally connected quotient morphism $a_r:\Sh(X)\to\Inv(X,r)$.
\end{theorem}

\begin{theorem}\label{stable}
Suppose the equivalent conditions of Theorem~\ref{main} hold. Take an \'etale atlas of the target of $a_r$ and write $b:P\to T$ for the resulting map of spaces. Consider the following conditions.
\begin{enumerate}
\renewcommand{\theenumi}{\roman{enumi}}
\item\label{composition} If $p:E\to X$ represents an object of $\Inv(X,r)$ and $d:D\to E$ represents an object of $\Inv(E,p^*r)$, the composite $pd$ represents an object of $\Inv(X,r)$.
\item\label{descent} For each open $V\subseteq T$, every sheaf on $b^{-1}V$ locally pulled back from $V$ along $b$ is globally pulled back from $V$.
\item\label{sc} Every locally constant sheaf on each fibre of $b$ is constant.
\end{enumerate}
These conditions are independent of the atlas and satisfy
\[
 \text{\ref{sc}}\ \Longrightarrow\ \text{\ref{descent}}\ \Longleftrightarrow\ \text{\ref{composition}} .
\]
If every point of $T$ is locally closed, all three are equivalent. For every sober $T$ and every point that is not locally closed, there is a quotient with target $\Sh(T)$ satisfying \ref{composition} whose fibre over that point is a circle. Theorem~\ref{class} identifies the quotient morphisms and their maps.
\end{theorem}

Theorem~\ref{main} does not imply condition~\ref{composition} in Theorem~\ref{stable}. The distinction is between splitting all sheaves that come from $X$ and splitting sheaves defined only after passage to a covering space. It persists for ordinary covering spaces, as follows already from Brazas and Fischer \cite[Proposition 2.5 and Corollaries 4.2--4.3]{BF}. Section~\ref{examples} gives a product example and describes the obstruction to coproducts at each infinite regular cardinal.

Barr and Diaconescu \cite[Theorem 6, pp.~312--314]{BD} relate cocompleteness of locally constant objects to splitting them all on one cover. Kock and Moerdijk \cite[Lemmas 4.2--4.3 and pp.~166--167]{KM} give the descent topos for a fixed connected atlas and express the invariant sheaves as a filtered union of these categories. Their Lemma~5.2 and Theorem~5.3 treat simply connected atlases. Their \S6 gives the local kernel, its \'etale base change and a kernel-pair qualification for recovery.

For spaces, Kock and Moerdijk \cite[Theorems 2.5--2.6, pp.~54--56]{KMT} show that for an open, locally connected relation a sheaf is invariant precisely when there is an atlas on which it is constant on every chart fibre. On each connected open chart of such a relation, constancy on each fibre is equivalent to descent. They recover the equivariant sheaves of an \'etale groupoid from a principal bundle whose structure map is an open surjection with connected, simply connected fibres and locally connected kernel relation \cite[Lemma 5.3 and Proposition 5.4, p.~73]{KMT}. For open, locally path connected, locally simply connected relations they identify the invariant sheaves with sheaves acted on by the monodromy groupoid, prove that this groupoid is essentially equivalent to an \'etale one, and obtain a characterization of \'etendues \cite[Theorems 3.6, 4.1 and A.4, pp.~64--67, 77]{KMT}. For smooth foliations of codimension $q$, Kock and Moerdijk's classification, reported by Moerdijk \cite[Theorem 5.8.1, p.~30]{Zar}, uses submersions to the fixed Haefliger \'etendue $B\Gamma^q$.

Here the passage from abstract coproducts to a common atlas uses retracts on individual charts, without an atomicity hypothesis or a colimit assumption on the inclusion. The target \'etendue may vary. We characterize the quotient maps and the continuous maps lifting to squares between them. To distinguish composition from simple connectedness we apply descent in every slice. At a locally closed point one can test any locally constant sheaf on its fibre by direct image inside an open restriction of the atlas. Example~\ref{generic} shows why this test can fail at every other kind of point.

\smallskip
\noindent{\small \textit{Acknowledgements.} Michel Hua's Problem~9 \cite[p.~449]{Hua} prompted this work.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{note} proposed the classification for simply connected fibres, the groupoid and continuation along fibres. GPT-6.3 Astra proved the broader classification and the coproduct, composition and locally closed point criteria.
No human has checked the proofs.}

\section{The common atlas}

For an open continuous surjection $q:U\to T$ with connected fibres, $q^*$ on sheaves is fully faithful. Indeed, a map over $U$ between two pullbacks gives the same function on stalks at all points of each fibre. For a fixed input its value varies continuously in a discrete set on that fibre. The resulting map between the \'etale spaces over $T$ is continuous because the projection from the pullback of the source is an open surjection.

If $q':V\to T'$ is another chart with $V\subset U$, the map $q$ is constant on each fibre of $q'$. It is locally constant there by agreement of germs, and the fibre is connected. Thus $q|_V$ factors through $q'$ by a continuous map, since $q'$ is quotient. In particular descent on a chart passes to all smaller charts. Where the kernel relations agree on an open $W$ in the overlap, there is a homeomorphism
\[
 q(W)\longrightarrow q'(W),\qquad q(x)\longmapsto q'(x)
\]
by openness of the maps. Consequently the factor map $T'\to T$ above is a local homeomorphism, using $W$ about a lift of each point of $T'$.

We will use the following way to shrink a finite family of charts about $x$. Take a smaller chart $q':V\to T'$ inside their intersection. Restrict it to $(q')^{-1}B$, where $B$ is an open neighbourhood of $q'(x)$ on which all the factor maps are injective. The restrictions of the original charts to this open have equal kernels and connected fibres. Indeed their fibres there are the full fibres of $q'$ over $B$. Thus opens with these two properties form a basis on each finite intersection.

To relate this to \cite[IV, 9.8.3(h)]{SGA}, a presentation of an invariant structure locally makes the sheaf a pullback along a quotient, with the corresponding identifications of stalks along its classes. Shrinking to our charts gives descent by the factorization just proved, which works also for an arbitrary representing quotient in place of $q$. Conversely a pullback on a chart gives these identifications and has the prescribed quotient, since the base change of the open quotient along an \'etale map is an open quotient. On any smaller chart two such structures agree by full faithfulness, applied to the identity of the underlying sheaf. The same argument for a map shows that every sheaf map respects the structures locally. Thus forgetting the structure gives the stated full subcategory. This is the invariant-sheaf criterion of Kock and Moerdijk \cite[Theorems 2.2 and 2.6, pp.~52--53, 55--56]{KMT} in the language of chart descent. Compare \cite[\S2]{KM}.

\begin{lemma}\label{retract}
If the coproducts in Theorem~\ref{main}(\ref{sum}) exist, including just those in the cardinal bound there, then \ref{atlas} holds.
\end{lemma}
\begin{proof}
For each $x$ choose a neighbourhood basis of charts of the prescribed size by shrinking a neighbourhood basis. Suppose none at $x$ works for all invariant sheaves. For each of these charts $q$ choose an invariant sheaf $A_q$ failing to descend on $q$. Invariant sheaves are closed under finite sums in $\Sh(X)$ by common refinement. Form
\[
 C=\coprod_q (A_q+1)\qquad\text{in }\Inv(X,r).
\]
Each $A_q+1$ is a retract of $C$, by sending all other summands to its distinguished section. Choose a chart $q$ from the basis where $C$ descends. The corresponding idempotent on its restriction comes from the quotient by full faithfulness and splits there by taking its image. Hence $A_q+1$ descends on $q$. So does $A_q$, by pulling back the first inclusion $1\to 1+1$ along $A_q+1\to 1+1$. This contradicts the choice of $A_q$. The charts working at the individual points give the desired cover.
\end{proof}

\subsection{The quotient for a fixed family of charts}

For a common family $q_i:U_i\to T_i$ we can take the disjoint unions $E=\coprod U_i$ and $T=\coprod T_i$. It is useful also to allow an arbitrary surjective local homeomorphism $p:E\to X$. Let $h:E\to T$ be an open continuous surjection to a sober space with connected fibres and suppose that $\ker h$ represents $p^*r$. Write $\mathcal D$ for the full category of sheaves $F$ on $X$ for which $p^*F$ descends along $h$. We adapt the construction of \cite[\S4]{KM} to keep track of the fibres of an atlas.

\begin{proposition}\label{fixed}
The category $\mathcal D$ is a topological \'etendue. Its inclusion into $\Sh(X)$ is the inverse image of a geometric morphism. For an atlas with base $T$ the corresponding map $b:P\to T$ is an open surjection with connected fibres. Locally on $P$ it is a chart of $r$ followed by a local homeomorphism, with the domain restricted to an open. It admits a basis of opens meeting each fibre in a connected set or the empty set.
\end{proposition}

\begin{proof}
The pullback $p^*r$ has a chart basis using the sheets of $p$. As $h$ is a chart for $p^*r$, the shrinking argument above gives a basis of $E$ consisting of images of sections $\sigma_i:U_i\to E$ of $p$ such that $q_i=h\sigma_i$ is a chart onto its open image $T_i\subseteq T$. Their intersections with the fibres of $h$ are connected when nonempty.

Use an \'etale groupoid $G$ on $T$. Its arrows record changes of section, with only the relations needed for gluing sheaves. For $p(e)=p(e')$ take a generator
\[
 [e',e]:h(e)\longrightarrow h(e').
\]
Put $[j,i,x]=[\sigma_j(x),\sigma_i(x)]$ on $U_i\cap U_j$. On any open $W$ in this intersection where the kernels agree and the restricted fibres are connected when nonempty, identify the generators $[j,i,x]$ and $[j,i,y]$ for $x,y\in W$ with $q_i(x)=q_i(y)$. Impose also
\[
 [e,e]=1_{h(e)},\qquad [e'',e'][e',e]=[e'',e]
\]
where defined. Inverses are given by reversing the pair.

Each $W$ as above gives a local bisection over $q_i(W)$, with target the change of chart on $W$. Products of these bisections and units give charts on the arrows with source as coordinate. To see that they define a topology, suppose two words represent the same arrow. Each identification of generators persists on a source neighbourhood. Indeed, two sections with the same value agree on an open neighbourhood because $p$ is a local homeomorphism. Changing the choice of $W$ at a fixed pair is therefore allowed on the open image of a common restriction, and the identification within $W$ uses one bisection. The unit and triangle relations likewise hold on open images of simultaneous neighbourhoods of the point in all charts involved. Inside a longer word, pull these neighbourhoods back along the preceding changes of chart. Intersecting for a finite sequence of relations proves that the two words agree near the given source. Thus these charts glue, the source and target are local homeomorphisms, and inversion and multiplication are continuous by reversal and concatenation.

A $G$-sheaf is a sheaf on $T$ with continuous left action on its \'etale space. For a sheaf $B$ on $T$, an action gives descent data for $h^*B$ along $p$ by the generators on $E\times_X E$. Conversely descent data give the action on the generators.
On each $W$, after identifying $q_i(W)$ with $q_j(W)$, full faithfulness of pullback along $W\to q_i(W)$ makes the isomorphism descend there. This gives both the identifications and continuous action along the bisection. The cocycle gives the triangle relation. Full faithfulness for $h$ identifies morphisms of descent data with equivariant maps. Since $p$ has local sections, descent here is ordinary gluing. Pull back to the sections and use the descent isomorphisms on their overlaps. This gives an equivalence of $G$-sheaves with $\mathcal D$.

For clarity, $G$-sheaves form a Grothendieck topos. Take the small site of opens of $T$, with arrows $L\to M$ the bisections on $L$ whose target is contained in $M$, and ordinary open covers. Covers pull back to covers along the homeomorphisms onto open images. Restricting a sheaf on this site to inclusions gives the underlying sheaf. Restriction along a bisection gives its inverse action on sections, since the bisection is invertible onto its image. Conversely continuous actions give these restrictions, with composition and gluing exactly as required. Finite limits and all small colimits are computed on the underlying sheaves, since pullback along source and target preserves them and the action is an isomorphism between these pullbacks satisfying the unit and cocycle identities. Thus the inclusion of $\mathcal D$ preserves these operations by the formulas on $U_i$. It has a right adjoint. In general for a colimit preserving functor $L$ out of a Grothendieck topos, the formula $V\mapsto\Hom(L(ayV),H)$ on a small site, with $ay$ the sheafified Yoneda functor, defines a sheaf since covering sieves become colimit presentations. It represents the right adjoint by writing sheaves as colimits of sheafified representables.

Write $s,t$ for source and target. The arrows over $T$ via $t$, acted on by left multiplication, form an object $S$ covering $1$. Restriction to units identifies the slice at $S$ with $\Sh(T)$. Its inverse sends $B$ to $s^*B$ over the arrows with action leaving the element of $B$ unchanged. Indeed an arrow $g$ carries the fibre at $1_{s(g)}$ isomorphically to that at $g$. This exhibits the \'etendue. Pulling back $S$ to $X$ gives an \'etale space $P$ with
\[
 \begin{gathered}
 E\times_X P=\{(e,g):t(g)=h(e)\},\\
 (e,g)\sim(e',[e',e]g)\quad(p(e)=p(e')),\qquad b([e,g])=s(g).
 \end{gathered}
\]
The formula for the inverse on the slice shows that $b$ induces the sliced geometric morphism. In bisection coordinates it is $q_i$ followed locally by the inverse change of coordinates from target to source. This gives openness and the asserted basis by the shrinking argument above.

For $z\in T$, the pieces of $b^{-1}(z)$ indexed by arrows $g$ with $s(g)=z$ are images of $h^{-1}(t(g))$ under $e\mapsto[e,g]$. Each is connected and nonempty. The piece for $g$ intersects that for $[e',e]g$ at the displayed identification whenever $h(e)=t(g)$. Writing $g$ as a word therefore connects every piece to the unit piece. This proves surjectivity and connectedness of the fibres.
\end{proof}

\section{Maps to \'etendues}

A topological \'etendue $Y$ has an object $S$ covering $1$ with $Y/S\simeq\Sh(T)$ for a space $T$, which we take sober by soberification. Call this an atlas. For a geometric morphism $f:\Sh(X)\to Y$, let $P\to X$ be the \'etale space of $f^*S$. The sliced morphism is induced by a continuous map $b$ in
\[
\begin{array}{ccc}
\Sh(P)&\xrightarrow{\Sh(b)}&\Sh(T)\simeq Y/S\\
\downarrow&&\downarrow\\
\Sh(X)&\xrightarrow{f}&Y .
\end{array}
\]
Indeed its inverse image on subterminals is a frame map, hence comes from a unique map $P\to T$ by sobriety. The opens generate, so this determines the inverse image.

We consider triples $(X,Y,f)$ subject to the following conditions.
\begin{enumerate}
\item[(A)] $b$ is an open surjection with connected fibres. There is a basis in $P$ of opens meeting each fibre in a connected set or the empty set.
\item[(B)] Whenever a sheaf $H$ on $X$ has the following local description on a cover by opens $U$, it is isomorphic to $f^*D$ for some $D\in Y$. The local description is
\[
 H|_U\simeq U\times_{f^*A} f^*C
\]
for an arrow $C\to A$ in $Y$ and a section $U\to f^*A$. The data may depend on $U$.
\end{enumerate}
Condition (B) only involves the inverse image and local sections. For instance $\Sh(S^1)\to\mathbf{Set}$ satisfies (A) but fails (B) by the connected double cover. Its local kernel has one class. The same relation yields a quotient satisfying (B) by Theorem~\ref{main}, since open arcs split every local system. Thus even requiring connected fibres in (A) does not determine the quotient. Under (A), the fibre condition of Theorem~\ref{stable}(\ref{sc}) implies (B).

\begin{lemma}\label{atlaschange}
Condition (A) and the simple connectedness condition of Theorem~\ref{stable} are independent of the atlas. Under (A) the local kernels of $b$ along sections of $P\to X$ define a pair $(X,\LK(f))$ as above. The construction is independent of the atlas, and $f$ is connected and locally connected.
\end{lemma}
\begin{proof}
For two atlases take their product. In either slice it is represented by a surjective local homeomorphism $T'\to T$, and the new map is $P\times_T T'\to T'$ by the description of inverse images on slices. Here a space \'etale over a sober space is sober. Indeed it is locally sober and $T_0$ (a chart at one lift excludes a different lift of the same point). A nonempty irreducible closed subset meeting an open sober neighbourhood has a generic point there, which is generic for the whole subset by density of that intersection. All stated conditions on $b$ are local on $T$ and are preserved and reflected by this base change.

Take sections of $P\to X$ locally. Two such sections together lift to the product atlas, where the maps to the two copies of $T$ are local homeomorphisms. Hence the kernels agree near each point, also when the sections come from different atlases. Using (A) within section images gives the required chart basis, since open subspaces of sober spaces are sober. Compare the construction by local sections for principal bundles in \cite[Lemma 5.2, pp.~71--72]{KMT}.

For connectedness, $b^*$ is fully faithful by the argument at the start of \S2. The same holds on the double and triple overlaps of the atlas by base change. Thus maps between inverse images descend uniquely, first on the atlas and then to $Y$, giving full faithfulness of $f^*$. Here and below we use descent for objects and maps along an epimorphism to $1$ in a topos. Explicitly, a descent isomorphism on the double overlap with the cocycle identity defines an equivalence relation on the object over the cover. Its effective quotient pulls back to that object by the descent isomorphism, and compatible maps descend through the quotient.

For local connectedness, on a basic open $V$ of (A), sections of $b^*B$ over $V$ correspond naturally to sections of $B$ over $b(V)$ by full faithfulness for $V\to b(V)$. Hence $b_!V=b(V)$, extended by colimits from the basis, gives a left adjoint to $b^*$. This formula commutes with base change by any local homeomorphism $T'\to T$. Indeed the pullback of $V$ over an open sheet of $T'$ has image the corresponding restriction of $b(V)$, and these images glue on their overlaps. Both sides preserve colimits, so the comparison holds for all sheaves. These canonical comparisons satisfy composition by the formula on basic opens. Applying $b_!$ to the restriction of a sheaf on $X$ to $P$ thus gives descent data on the atlas of $Y$. The descended object represents $f_!$ by the adjunction on the atlas and double overlap. The same base change argument for an arbitrary object of $Y$, represented on the atlas by a local homeomorphism, gives the indexed adjunction, hence local connectedness. In particular $f$ is open. On subobjects in any slice the image of the left adjoint in the terminal object gives the left adjoint on subterminals, compatible with base change.
\end{proof}

\begin{lemma}\label{image}
Under (A) the sheaves with the local description in (B) form exactly $\Inv(X,\LK(f))$. Thus (B) holds if and only if $f^*$ identifies $Y$ with this category.
\end{lemma}
\begin{proof}
Choose a chart $q:U\to V\subset T$ along a section of $P$, shrinking $U$ as needed. On $U$ the restrictions of $f^*C\to f^*A$ are pulled back from $V$, using $C\times S\to A\times S$ in the slice. Every section of the latter inverse image of $A$ over $U$ descends by full faithfulness. Thus the local description implies chart descent.

Conversely, an invariant sheaf descends on a covering family of such charts by shrinking. A sheaf on $V$ extends to a sheaf on $T$ by composing its \'etale map with the open inclusion. Write this as $C\to S$ in $Y$. Its pullback along the chosen section gives the required description with $A=S$. Every $f^*D$ has that description with $A=1$. Now use connectedness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{retract} gives \ref{sum} $\Rightarrow$ \ref{atlas}. Apply Proposition~\ref{fixed} to the disjoint unions of the domains and targets of a common family. Then $\mathcal D=\Inv(X,r)$, and its quotient morphism $a_r$ satisfies (A) with local kernel $r$, by the formula on the unit bisections. Lemmas~\ref{atlaschange} and~\ref{image} give connectedness, local connectedness and (B). This proves \ref{etendue}, which implies \ref{topos} and hence \ref{sum}.
\end{proof}

\begin{theorem}\label{class}
The pairs in Theorem~\ref{main} satisfying its equivalent conditions, with all maps $u$ as in \S1, are equivalent over spaces to the triples satisfying (A) and (B). An arrow of triples is the isomorphism class of a continuous $u:X_1\to X_2$, a geometric morphism $v:Y_1\to Y_2$ and an isomorphism
\[
 \alpha:f_1^*v^*\xrightarrow{\sim}u^*f_2^* .
\]
Over each $u$ the category of such lifts is empty or equivalent to the terminal category. The equivalence restricts to pairs satisfying condition~\ref{composition} of Theorem~\ref{stable} and triples satisfying (A) and condition~\ref{descent} of that theorem on their atlas. It also restricts on both sides to condition~\ref{sc}. In either restriction (B) is automatic.
\end{theorem}

\begin{proof}[Proof apart from the last assertion]
Associate $\LK(f)$ to a triple and $a_r$ to a pair. The two identifications on objects follow from the preceding proof and Lemma~\ref{image}. We check precisely which $u$ lift.

Given a square, take a local section of the second atlas near $u(x)$. On a sufficiently small chart of the first atlas near $x$ its pullback becomes a section of $f_1^*v^*S_2$ by $\alpha$. On each connected chart fibre this section is constant in the pullback coordinates. For every open $V\subset T_2$ viewed as a subobject of $S_2$, membership in $f_1^*v^*V$ is therefore constant along that fibre. Indeed the inclusion itself is a pullback on the very same chart. Thus the second chart coordinate of $u$ has constant membership in every open and is constant since $T_2$ is $T_0$. This gives the germ inclusion $\LK(f_1)\subseteq u^*\LK(f_2)$.

Conversely the inclusion makes $u^*$ preserve invariant sheaves. Locally choose a target chart of descent, then a source chart mapping into it where the inclusion holds on representatives. Such a choice follows by taking a smaller source chart inside the neighbourhood of agreement and using factorization through its quotient as in \S2. The target coordinate of $u$ factors continuously through this quotient. Hence the pulled back sheaf descends. Via Lemma~\ref{image} this gives a functor $v^*$ and the required isomorphism. It preserves finite limits and colimits since $f_1^*$ preserves them and reflects isomorphisms. It has a right adjoint by the argument in Proposition~\ref{fixed}.

A transformation of lifts over $u$ is a transformation of the inverse images respecting the displayed isomorphisms. Between any two lifts it exists uniquely and is invertible by full faithfulness of $f_1^*$, applied to the comparison $\alpha_2^{-1}\alpha_1$. This uniqueness supplies the composition and identity compatibilities. Passing to isomorphism classes gives the claimed equivalence.
\end{proof}
\section{Slicing and simply connected fibres}

Say that a connected space is \emph{simply connected for sheaves} if every locally constant sheaf of sets on it is constant. We use no hypothesis about paths. The next lemma compares this fibre condition with the descent notion of \cite[\S5, especially Lemma 5.1]{KM}. The fibrewise criterion is Kock and Moerdijk's Theorem~2.5 and its accompanying remark \cite[pp.~54--55]{KMT}. We give a proof by extension of sections and then prove the converse test at locally closed points.

\begin{lemma}\label{fibre}
Let $b:P\to T$ satisfy (A) as a map of spaces. A sheaf $K$ on $P$ descends along $b$ if and only if its restriction to each fibre is constant. Consider the following further conditions.
\begin{enumerate}
\item All fibres of $b$ are simply connected for sheaves.
\item For each open $V\subseteq T$, every sheaf on $b^{-1}V$ locally pulled back from $V$ descends along $b^{-1}V\to V$.
\end{enumerate}
The first implies the second. The second implies simple connectedness for sheaves of the fibre at every locally closed point.
\end{lemma}

\begin{proof}
A pullback has constant restrictions. For the converse extend a section along each fibre and prove that the resulting section is continuous using the basis in (A). Let $a$ be a section on a basic open $V$. Over $b^{-1}b(V)$ each fibre has a unique section extending $a$ on its intersection with $V$, by constancy and connectedness of both sets. Denote the resulting set-theoretic section by $c$.

Let $D$ be the open set where $c$ locally agrees with a continuous section. In a fibre $P_z$ take $x$ in the relative closure of $D\cap P_z$. Choose a basic neighbourhood $W$ of $x$ in $b^{-1}b(V)$ and a continuous section $d$ on $W$ through $c(x)$. On $W\cap P_z$ the two sections agree by connectedness. At a point of $W\cap D\cap P_z$ they consequently agree on an open neighbourhood $N$ in $W\cap D$, since the sheaf is \'etale. They agree throughout $W\cap b^{-1}b(N)$ by connectedness on each fibre of $W$. This open contains $x$. Thus $D\cap P_z$ is also closed and, since it meets $V$, is the entire fibre.

It follows that $b^*b_*K\to K$ is surjective on stalks. Two sections over inverse images of neighbourhoods that agree at one point agree on a neighbourhood of it and hence on the inverse image of the open image of that neighbourhood, again by connectedness. This proves injectivity as well.

A sheaf locally pulled back from the base restricts to a locally constant sheaf on each fibre. Applying the first assertion to each open restriction proves the forward implication, as in Kock and Moerdijk \cite[Proposition 5.4, p.~73]{KMT}.

Conversely, let $z$ be closed in some open $V\subseteq T$. Replace $T$ by $V$ and $P$ by $b^{-1}V$. For a locally constant sheaf $L$ on $P_z$ write $i:P_z\hookrightarrow P$ and $j:\{z\}\hookrightarrow T$. Then $i_*L$ is locally pulled back from $T$. Outside the closed fibre it is terminal. Near a point of the fibre, take an open on whose fibre intersection $L$ is constant with value $M$. On this open the assertion follows from the isomorphism
\[
 b^*j_*M\longrightarrow i_*\underline M_{P_z}.
\]
Indeed, on a basic open $W$ the sections on the left are $(j_*M)(bW)$ by full faithfulness on $W$. On the right they are the locally constant functions on $W\cap P_z$. The map identifies the two sets, both $M$ if $z\in bW$ and singletons otherwise. Descent makes $i_*L$ a pullback, so its restriction $L$ to the fibre is constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stable} and completion of Theorem~\ref{class}]
Let $f$ satisfy (A) and condition~\ref{descent} of Theorem~\ref{stable} for an atlas $S$. We first explain why all its slices satisfy (B). On the base we use the descent argument of Kock and Moerdijk \cite[Lemmas 5.2--5.3, pp.~71--73]{KMT} for a principal \'etale groupoid bundle, using condition~\ref{descent} in place of their hypothesis on simple connectedness. Pull a sheaf with the local description in (B) back to $P$. It is locally pulled back from $T$ by the chart description in Lemma~\ref{image}, so it descends to an object of $Y/S$. The gluing isomorphism on $P\times_X P$ descends to the double overlap of $S$ by full faithfulness there, and satisfies the cocycle by faithfulness on the triple overlap. Descent along $S\to 1$ gives the object of $Y$ required by (B).

For any $A\in Y$, let $p:E\to X$ represent $f^*A$. The slice $f_{/A}:\Sh(E)\to Y/A$ has atlas $A\times S\to A$. Its map of spaces is the base change of $b$ by the local homeomorphism $T_A\to T$ representing $A\times S\to S$. Condition~\ref{descent} holds on this base change. Cover each open of $T_A$ by sheets over opens in $T$, descend there, and glue by full faithfulness on overlaps. Thus the same proof gives (B) for $f_{/A}$. Its local kernel is $p^*\LK(f)$, since in local sheets the atlas map is unchanged. Put $r=\LK(f)$. We have shown that
\[
 \Inv(X,r)_{/f^*A}\longrightarrow\Inv(E,p^*r)
 \tag{1}\label{slice}
\]
is an equivalence. Here the functor views a map of \'etale spaces over $X$ as an \'etale space over $E$. Under $\Inv(X,r)\simeq Y$ it is the sliced inverse image. This proves closure under composition.

Conversely, suppose (A), (B) and closure under composition hold. The functor \eqref{slice} is fully faithful because $\Inv(X,r)$ is full in $\Sh(X)$, and takes values in the indicated category by the local description of a sliced inverse image. Composition gives essential surjectivity. For an open $V\subseteq T$ take $A\to S$ to be the corresponding subobject. Then $E=b^{-1}V$, $Y/A\simeq\Sh(V)$ and \eqref{slice} is pullback along $b^{-1}V\to V$. Every locally pulled back sheaf there is invariant. This proves condition~\ref{descent} for every atlas. Lemma~\ref{fibre} gives the assertions about simple connectedness. Applying the result to $a_r$ gives Theorem~\ref{stable}, with the distinctions illustrated below. The restrictions of the classification follow because the equivalence on objects identifies the quotient maps over $X$ and hence identifies their sliced maps for corresponding atlases.
\end{proof}

There is also a way to recognize the fibre condition before constructing $a_r$. In Kock and Moerdijk's Lemma~5.3 \cite[p.~73]{KMT} the \'etale map is already a principal bundle for a given groupoid. Here no groupoid action on $E$ is assumed. The issue is to prove simple connectedness for the fibres of the resulting atlas map $b$, which may differ from $h$.

\begin{corollary}\label{witness}
For a pair with the chart basis of \S1, the quotient of Theorem~\ref{main} exists with fibres simply connected for sheaves if and only if there are a surjective local homeomorphism $p:E\to X$ and an open continuous surjection $h:E\to T$ to a sober space, with fibres simply connected for sheaves, such that $p^*r$ is represented by $\ker h$.
\end{corollary}
\begin{proof}
Necessity follows by pulling back an atlas. Conversely $h$ has the basis of (A). Indeed in sheets of $p$ take smaller charts and apply the factorization and shrinking of \S2 with $h$ as the larger chart. For every invariant $F$ on $X$, $p^*F$ is locally pulled back from $T$ and thus descends along $h$ by Lemma~\ref{fibre}. Conversely descent of $p^*F$ along $h$ implies invariance of $F$ by restriction to small sections. Thus $\mathcal D=\Inv(X,r)$ in Proposition~\ref{fixed}, which gives an atlas for $a_r$.

We prove simple connectedness for sheaves of each $P_z=b^{-1}(z)$, even for points that are not locally closed. Pull a locally constant sheaf $L$ on $P_z$ back to
\[
 E\times_X P_z\ =\coprod_{s(g)=z} h^{-1}(t(g)).
\]
This is a topological sum since $s^{-1}(z)$ is discrete. On each summand the pullback is constant, canonically with value its set $M_g$ of sections. For a generator $k=[e',e]$ with $h(e)=t(g)$, gluing over the point $[e,g]=[e',kg]$ gives a bijection $M_g\to M_{kg}$ by evaluation at $e,e'$. For fixed $g$ and $k$ it respects the identifications on $W$ in Proposition~\ref{fixed}. Indeed, for each fixed input its value is continuous into the discrete set $M_{kg}$ on the single connected fibre of $q_i|_W$ in question. This continuity follows by restricting the two trivializations along $\sigma_i,\sigma_j$ and using the gluing of $L$. The unit and triangle relations hold by evaluation in the same stalk of $L$. Therefore, transporting from $M_{1_z}$ along any word for $g$ gives the same bijection to $M_g$. These identifications trivialize the descended sheaf since the displayed sum maps to $P_z$ by a surjective local homeomorphism.
\end{proof}
\section{Distinguishing the hypotheses}\label{examples}

\begin{example}[Coproducts of bounded size]
For each infinite regular cardinal $\kappa$ there is a connected, locally path connected Hausdorff space whose locally constant sheaves admit coproducts indexed by fewer than $\kappa$ objects and fail to admit some $\kappa$-indexed coproduct. This extends the countable obstruction of \cite[p.~314]{BD} and \cite[Example 2.3]{KM}.
\end{example}
\begin{proof}
Join $\kappa$ circles $C_i$ at a single point $o$. An open set meets each circle in an open and, if it contains $o$, contains all but fewer than $\kappa$ entire circles. These rules define a Hausdorff topology, since one can separate off a closed arc avoiding $o$ on any one circle. Neighbourhoods of $o$ may be shrunk to unions of full circles and open arcs around $o$, giving local path connectedness.

For fewer than $\kappa$ local systems choose trivializing neighbourhoods at $o$. By regularity fewer than $\kappa$ circles are exceptional in at least one choice. Keep the others whole and take a proper open arc about $o$ on each exceptional circle. Every system is trivial on the resulting open. Indeed for each system keep its original trivialization on the whole circles, and trivialize on the arcs by interval lifting with the same labelling at $o$. On a smaller arc about $o$ on each exceptional circle these agree with the original trivialization, since two trivializations of a local system agreeing at a point agree on any connected intersection containing that point. Together these smaller arcs and the whole circles form a neighbourhood of $o$, proving continuity there. Away from $o$ continuity is ordinary continuity on an arc. This provides a common neighbourhood, so the sheaf coproduct is locally constant.

For each $i$ let $A_i$ be pulled back from the connected double cover of $C_i$ by collapsing all other circles to $o$. A coproduct of the $A_i+1$ would split these objects simultaneously on some connected neighbourhood of $o$ by the retract argument of Lemma~\ref{retract}. That neighbourhood contains an entire $C_i$, where $A_i$ is nontrivial. This is impossible.
\end{proof}

\begin{example}[A quotient without closure under composition]
Take $K=(S^1)^{\Z}$ with its product topology, let $\sigma$ shift the coordinates by one, and put
\[
 P=K\times\R,\qquad X=P/\langle(x,t)\mapsto(\sigma x,t+1)\rangle .
\]
Use the one-class relation on $X$. Its invariant sheaves form the topos of $\Z$-sets, but condition~\ref{composition} of Theorem~\ref{stable} fails.
\end{example}
\begin{proof}
The projection $P\to X$ is a covering by using intervals of length less than one. The space $X$ is compact as the image of $K\times[0,1]$, Hausdorff by the local product charts over $\R/\Z$, and locally path connected by basic product neighbourhoods.

Every local system on $X$ becomes trivial on $P$. Indeed a trivializing box at $(1,0)$ for the pullback restricts only finitely many circle coordinates, say those in $J$. Every loop based there with constant coordinates in $J$ and constant real coordinate acts trivially on the stalk. By deck translation, followed by change of base point along the real factor, the same holds with $J$ replaced by $J+n$. Choose $n$ making the two finite sets disjoint. Since
\[
 \pi_1(P,(1,0))=\prod_{i\in\Z}\Z
\]
by coordinatewise paths and homotopies, the two subgroups vanishing on $J$ and $J+n$ together generate the whole group. Trivial monodromy trivializes the system by transporting each stalk element along paths. This gives continuous sections on a locally path connected space, using path connected trivializing neighbourhoods. Descent along $P\to X$ of constant sheaves is exactly a $\Z$-action, since $P$ is connected and $P\times_X P$ is a sum of copies of $P$ indexed by the deck translations.

Now pull back the circle double cover to $P$ along coordinate zero. Its composite with $P\to X$ cannot be a covering. Otherwise, after pulling that composite back to $P$ it would be trivial. The part over the diagonal of $P\times_X P$ is an open and closed summand, hence trivial as well by connectedness of $P$. This contradicts restriction to circle zero.

Thus even a covering splitting all the coverings of $X$ can have nontrivial coverings of its own. The shift on the shrinking wedge of circles in \cite[\S2 and Corollary 4.3]{BF} already yields this phenomenon. The product here makes the two generating subgroups explicit.
\end{proof}

\begin{example}[An arbitrary point that is not locally closed]\label{generic}
Let $T$ be sober and $z\in T$ not locally closed. There is a quotient $\Sh(X)\to\Sh(T)$ with $X$ sober satisfying condition~\ref{composition} of Theorem~\ref{stable} whose fibre over $z$ is a circle.
\end{example}
\begin{proof}
Every neighbourhood $V$ of $z$ contains a point $y\ne z$ of $\overline{\{z\}}$, since otherwise $z$ would be closed in $V$. Every neighbourhood of such a $y$ contains $z$. For instance one can take the generic point of $\mathbb N\cup\{z\}$ with nonempty opens the cofinite subsets containing $z$.

To $T\times S^1$ adjoin one point $p_y$ for each $y\ne z$. On the resulting space $X$, keep $T\times S^1$ open with its product topology and give $p_y$ the neighbourhood basis
\[
 \{p_y\}\cup(V\times S^1),\qquad V\text{ an open neighbourhood of }y.
\]
This space is sober. The product is sober, since an irreducible closed subset of a product is the product of the closures of its projections by the open rectangle test. An irreducible closed subset of $X$ meeting the product thus has a generic point there by density of its intersection with the product. One missing the product is a singleton since the added subspace is discrete. Uniqueness follows from $T_0$.

Extend the projection $b:X\to T$ by $b(p_y)=y$. This is an open continuous surjection. The displayed neighbourhoods and rectangles using connected open arcs give the basis of (A). The fibre over $z$ is a circle, and each other fibre is connected because the only relative neighbourhood of $p_y$ is the whole fibre.

On $b^{-1}V$ for any open $V$ of $T$, let a sheaf be locally pulled back from $V$. It is constant on every fibre over $y\ne z$ in $V$ by the description at $p_y$. If $z\in V$, choose $y\in V\cap\overline{\{z\}}$ different from $z$. The same neighbourhood of $p_y$ contains the entire circle over $z$, so the sheaf is constant also on that fibre. Lemma~\ref{fibre} gives descent for every $V$. Thus $\Sh(b)$ satisfies (A) and condition~\ref{descent} of Theorem~\ref{stable}, with the identity atlas. It is the quotient for the local kernel of $b$ by Theorem~\ref{class}, and invariant \'etale maps compose. Yet the circle double cover is nontrivial. Thus descent in the sense of \cite[\S5]{KM}, even on every open restriction here, can fail after base change to a point.
\end{proof}

\subsection{Application to stratum maps}

For a finite poset $I$ give the label space the topology of upper sets. In the setting of \cite[Proposition 1.42, pp.~43--44]{V}, the closed sets $X_i$ are unions of the strata $S_j$ for $j\leq i$, and $S_i$ is dense in $X_i$. These conditions make the label map $b:X\to I$ continuous and open. Indeed downsets have closed inverse images by finiteness. An open meeting $S_j$ for $j\leq i$ meets $X_i$ and hence $S_i$. This is the part of the stratum criterion used here.

Suppose in addition that all strata are nonempty and connected and that $X$ has a basis meeting each stratum in a connected set or the empty set. Then $b^*$ identifies $\Sh(I)$ with all sheaves locally constant on each stratum if and only if each stratum is simply connected for sheaves. For sufficiency apply Lemma~\ref{fibre}. Conversely $I$ is sober with locally closed points, since every nonempty irreducible downset of a finite poset has a greatest element. For an open $V\subseteq I$ any sheaf locally pulled back from $V$ on $b^{-1}V$ extends by the empty sheaf outside, by composing its \'etale map with the open inclusion. This extension is locally constant on each stratum, since each lies wholly inside or outside $b^{-1}V$. The assumed equivalence therefore gives descent on every $V$, so Lemma~\ref{fibre} gives necessity.

\end{document}